\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Unbounded Normal Rank for Hyperbolic Homology Spheres},pdfauthor={Sayed Barez},
 pdfsubject={Normal generation in smooth integral homology cobordism classes},
 pdfkeywords={homology spheres, normal rank, hyperbolic 3-manifolds, quaternion bundles}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\RP}{\mathbb{RP}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Ad}{Ad}

\allowdisplaybreaks[1]
\title{\LARGE Unbounded Normal Rank for\\[3pt] Hyperbolic Homology Spheres}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every positive integer $m$, each smooth integral homology cobordism class of oriented integral homology $3$-spheres has a hyperbolic representative $Y$ with the following property. Every $m$ elements of $\pi_1(Y)$ lie in the kernel of a common homomorphism to $\mathrm{SO}(3)$ with dense image. In particular, the normal rank of $\pi_1(Y)$ exceeds $m$. We construct a perfect group of normal rank exactly $m+1$ with a balanced presentation and a residually finite quotient of the same normal rank. The lower bound comes from the top Stiefel--Whitney class of a bundle over a product of real projective spaces. Local deformations of quaternionic rotations supply the relations needed to realize the group by a smooth homology ball.
\end{abstract}

\section{Introduction}

The \emph{normal rank} or \emph{weight} of a group $G$ is
\[
 w(G)=\min\{|T|: T\subseteq G,\ \langle\!\langle T\rangle\!\rangle_G=G\}.
\]
For the fundamental group of an integral homology sphere the abelianization gives no lower
bound beyond zero. A different way to test a tuple is to find a nontrivial representation
that kills all its entries. We construct a compact family of representations in which every
sufficiently short tuple has such a witness.

\begin{theorem}\label{thm:main}
Let $Y_0$ be a closed oriented integral homology $3$-sphere and let $m\geq 1$. There is a
closed hyperbolic integral homology $3$-sphere $Y$ joined to $Y_0$ by a smooth integral homology
cobordism such that
\[
                         w(\pi_1(Y))>m.
\]
More precisely, there is a compact family $\mathcal R\subseteq\operatorname{Hom}(\pi_1(Y),\SO)$ of dense-image representations such that
\[
 \pi_1(Y)^m=\bigcup_{\rho\in\mathcal R}(\ker\rho)^m.
\]
If $Y_0$ bounds a smooth integral homology $4$-ball, so does $Y$.
\end{theorem}

A smooth integral homology cobordism from $Y_0$ to $Y$ is a smooth compact oriented
manifold with boundary $-Y_0\sqcup Y$ in which both boundary inclusions induce integral
homology isomorphisms. Representation spaces carry the topology of pointwise convergence.

Theorem~\ref{thm:main} answers Problem~3.39(c) of the K3 problem list \cite[p.~159]{K3}. Part
(d) asks for Seifert fibered examples and is a separate question. Chen and Lodha
\cite[Theorem~A and \S7]{CL} answered Wiegold's question on normal generation of perfect
groups and constructed homology spheres of normal rank at least two. Daemi, Liu and Miller
Eismeier \cite{DLM} proved that hyperbolic integral homology spheres have unbounded Dehn
surgery number. Normal rank bounds the surgery number from below, since the meridians of a
surgery link normally generate the group of the filled manifold. Thus the lower bound on
normal rank gives the corresponding surgery bound in each homology cobordism class.

The group used in the construction has a more precise weight. We call a presentation
\emph{balanced} if it has equally many generators and relators. Its exponent matrix records
the exponent sums of the generators in the relators, with one row per relator.

\begin{theorem}\label{thm:algebra}
For every $m\geq 1$ there is an epimorphism $P\to H$ of perfect groups with
\[
                        w(P)=w(H)=m+1.
\]
The group $P$ has a finite balanced presentation with unimodular exponent matrix. The group
$H$ is finitely generated and residually finite. Both admit compact families of dense-image
representations into $\SO$ whose kernels cover all $m$-tuples as in Theorem~\ref{thm:main}.
\end{theorem}

\paragraph{Proof strategy.}
The imaginary parts of $m$ sections of a suitable quaternion bundle have a common zero. At
this point the sections take central values, so conjugation on the imaginary quaternions
kills all of them. To use this observation we need a finitely generated group of sections
that is large at \emph{every} point. We also need to control its normal generators and the
number of relations in a presentation mapping onto it.

The essential construction is local. We vary a rotation inside a single trivialization and
compare powers before and after the variation. Their ratio gives a relation valid on the
whole base, including the region where the rotation is cut off. The resulting relations have
exponent sum one in the new generators. This allows us to impose the identities for normal
generation while keeping a balanced presentation. A handle construction and invertible
hyperbolization then give Theorem~\ref{thm:main}.

\section{Simultaneous zeros and representations}

Let $L$ and $M$ be the pullbacks of the tautological real line bundles on the two factors of
\[
 B=\RP^{2m}\times\RP^m,\qquad E=L\oplus M\oplus(L\otimes M).
\]
Give $E$ the direct sum metric. Unit vectors $x$ and $y$ in the two lines give an orthonormal
frame $(x,y,x\otimes y)$. Changing either sign reverses two frame vectors, so these frames
orient $E$.

\begin{lem}\label{lem:zero}
Every $m$ continuous sections of $E$ have a common zero. There are $m+1$ smooth sections with
no common zero.
\end{lem}
\begin{proof}
Write $a=w_1(L)$ and $b=w_1(M)$. The cohomology ring and the Whitney product formula give
\[
 H^*(B;\F_2)=\F_2[a,b]/(a^{2m+1},b^{m+1}),\qquad
 w_3(E)=ab(a+b).
\]
Consequently
\[
 w_{3m}(E^{\oplus m})=a^mb^m(a+b)^m=a^{2m}b^m\ne0.
\]
Only the term $a^m$ of the last power survives multiplication by $b^m$. A nowhere vanishing
section of the direct sum would split off a trivial line and force this class to vanish.

For the other direction, use unit representatives $x\in S^{2m}$ and $y\in S^m$. In the
indicated frame put
\begin{equation}\label{eq:explicit}
 v_i=(x_i,y_i,x_{m+i}y_{m+1})\quad(1\leq i\leq m),\qquad
 v_{m+1}=(0,y_{m+1},0).
\end{equation}
The signs under a change of representatives agree with those of the frame. At a common zero
of the first $m$ sections, $y$ must lie on the last coordinate axis. Hence
$x_{m+1},\ldots,x_{2m}$ vanish as well. The only common zero is the pair of last coordinate
lines, and $v_{m+1}$ is nonzero there.
\end{proof}

The metric and orientation give a cross product on $E$. On $\R\oplus E$ the rule
\[
 (s,u)(t,v)=(st-\langle u,v\rangle,sv+tu+u\times v)
\]
defines fiberwise quaternion multiplication. Write $\mathcal U$ for the bundle of unit
quaternions and $\mathcal S$ for the group of continuous sections of $\mathcal U$. Each
oriented orthonormal frame identifies a fiber of $\mathcal U$ with $\SU$. The kernel of its
conjugation action on the imaginary part is $\{1,-1\}$.

\begin{prop}\label{prop:family}
Let $H\leq\mathcal S$ have dense image in $\SO$ under evaluation followed by conjugation at
each point of $B$. Then $H$ has the family of representations in Theorem~\ref{thm:algebra}.
There are $m+1$ exponential sections of $\mathcal U$ that are never simultaneously central.
\end{prop}
\begin{proof}
Index the representations by the oriented orthonormal frame bundle of $E$. This bundle is
compact, and evaluation on each fixed section is continuous in the frame. Its image in the
representation space is therefore compact. Given $m$ elements of $H$, apply
Lemma~\ref{lem:zero} to their imaginary parts. Every frame over a common zero yields a
representation killing all the elements.

For the last assertion take $u_i=\exp(\eps v_i)$ with $v_i$ as in \eqref{eq:explicit} and
$0<\eps\max_i\|v_i\|_\infty<1$. On the ball of radius one in the imaginary quaternions only
zero exponentiates to a central element.
\end{proof}

\section{Local deformations of quaternionic rotations}\label{sec:local}

In an oriented orthonormal frame, fix the unit quaternions
\[
 p=\mathbf i,\qquad q=\cos(\pi/3)+\sin(\pi/3)v,\qquad
 v=-r\mathbf i+\sqrt{1-r^2}\mathbf j,\quad r=\frac{\cos(\pi/5)}{\sin(\pi/3)}\in(0,1).
\]
Then $p^2=q^3=(pq)^5=-1$. Indeed $\operatorname{Re}(pq)=r\sin(\pi/3)=\cos(\pi/5)$. The
rotations by $p,q$ have no common invariant line. The angle of $\Ad_q$ is $2\pi/3$, so only
$\R v$ is invariant. The half-turn by $p$ does not preserve it. By orthogonality the action
has no invariant plane either.

\subsection{A finite list of sections}
Take finitely many open sets $V_j$ covering $B$, each with closure inside an oriented
orthonormal trivialization. Using a cutoff equal to one on $\overline V_j$ and supported in
that trivialization, extend $p,q$ to sections $p_j,q_j$ by multiplying their logarithms by
the cutoff and exponentiating. Include $r_j$ made the same way from $\exp(\pi\sqrt{2}\mathbf
i)$. Write $A$ for this finite list of sections. All of them are exponentials of continuous
sections of $E$. The image of $A$ at any point generates a dense subgroup of $\SO$ after
projection. On a chart covering the point the closure contains the circle of rotations around
$\mathbf i$, and its conjugate by $q$ has a different axis, since $\Ad_q$ does not preserve
$\R\mathbf i$. The two axes and their bracket span the Lie algebra, hence the closed subgroup
is $\SO$.

\subsection{A relation supported on one chart}
For a real continuous function $t$ supported in $V_j$, define $d=d_j(t)$ in that chart and
extend by the identity.
\[
 d=\exp(tv)p\exp(-tv)p^{-1}.
\]
As $\exp(tv)$ commutes with $q$, we have the following \emph{global} identities in $\mathcal S$.
\[
 R_2=(d p_j)^2p_j^{-2}=1,\qquad
 R_5=(d p_jq_j)^5(p_jq_j)^{-5}=1.
\]
On the support the powers of both conjugate rotations are $-1$. Off it the two sides being
compared are identical even where $p_j,q_j$ are varying.

For the presentation we retain only the single relation
\begin{equation}\label{eq:variation}
                         R_5 R_2^{-2}=1.
\end{equation} Its exponent sum on $d$ is $5-2\cdot2=1$, with zero sums on every other
generator. Moreover, setting $p_j=q_j=1$ reduces it to $d=1$. These two properties allow the
same presentation to control abelianization and the normal closure.

The comparison of powers is essential here. A constant imaginary unit in every fiber would
contradict Lemma~\ref{lem:zero}. In the region where a cutoff changes, even the square of
$p_j$ can differ from $-1$. Both ratios remain trivial on this region, because $d$ is already
the identity there.

\begin{lem}\label{lem:factor}
Every section $\exp a$, $a$ a continuous section of $E$, is a finite product of conjugates of
elements $d_j(t)$ by words in $p_j,q_j$.
\end{lem}
\begin{proof}
The tangent at zero of the path $d(t)=\exp(tv)p\exp(-tv)p^{-1}$ is $v-\Ad_p v\ne0$. Its orbit
under the adjoint actions of words in $p,q$ spans $\R^3$, since the span is invariant. Choose
three words $w_1,w_2,w_3$ whose translates are a basis. For example, for $1,q,pq$ the
determinant in the frame $(\mathbf i,\mathbf j,\mathbf k)$ is $2\sqrt3/3-2\sqrt{15}/9$. The map
\[
 (t_1,t_2,t_3)\longmapsto \prod_{\ell=1}^3 w_\ell d(t_\ell)w_\ell^{-1}
\]
has invertible derivative at zero. Use a smooth local inverse near $1$ taking $1$ to zero.
Take a partition of unity $\phi_j$ with supports inside $V_j$. For a sufficiently large
integer $N$ every $\exp(\phi_j a/N)$ lies in this inverse neighborhood in its chart.
Substitute $p_j,q_j$ in the conjugating words. The three parameter functions extend by zero,
since the inverse takes $1$ to zero. Thus the factorization holds globally for each piece.
Finally
\[
 \exp a=\prod_j \big(\exp(\phi_j a/N)\big)^N
\]
because all factors at a point come from one line in the Lie algebra.
\end{proof}

\section{Finite presentations and normal generation}

Fix $u_1,\ldots,u_{m+1}$ as in Proposition~\ref{prop:family}. We first work inside the full
section group $\mathcal S$, with commutator convention $[u,b]=ubu^{-1}b^{-1}$.

\begin{lem}\label{lem:comm}
Each $a_0\in A$ is a finite product of conjugates of commutators $[u_i,b]$ by elements of
$A\cup\{1\}$, with $b$ an exponential section. 
\end{lem}
\begin{proof}
Choose variables $B_{i,h}\in E_z$ at $z\in B$ and a fixed ordering. Near the zero section consider
\[
 F_z(B_{\bullet})=\log\prod_{i,h} h(z)[u_i(z),\exp B_{i,h}]h(z)^{-1},
 \qquad h\in A\cup\{1\}.
\]
Its derivative $D_z$ at zero is the sum of $\Ad_{h(z)}(\Ad_{u_i(z)}-I)B_{i,h}$. Some $u_i(z)$
is noncentral. Its difference operator has image the orthogonal plane to its axis. For a
chart containing $z$, the identity and $p_j,q_j$ send this plane to at least two different
planes. Thus $D_z$ is onto.

Here $D_z$ acts from a direct sum of copies of $E_z$ to $E_z$. The right inverses
$J_z=D_z^*(D_zD_z^*)^{-1}$ vary continuously. The derivative of $F_z J_z$ at zero is
identity. The fiber derivatives are continuous in the base point and the fiber variables.
Compactness gives a common closed ball of radius $\delta>0$ on which its derivative differs
from identity by at most $1/2$. For any continuous section $b_0$ of norm $<\delta/2$, iterate
$x\mapsto x-F_z(J_z x)+b_0(z)$ from zero. The Lipschitz constant is at most $1/2$ and the
image of zero has norm less than $\delta/2$. Thus this contracts the ball into itself, so the
uniform limit is continuous and solves the equation with $B_{\bullet}=J_z x$. Apply this to a
logarithm of $a_0$ divided by a large integer and take the corresponding power.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:algebra}]
Apply Lemma~\ref{lem:factor} to all $u_i$ and all auxiliary $b$'s in the finitely many
identities for $A$ from Lemma~\ref{lem:comm}. This requires only a finite list $D$ of
sections $d_j(t)$. Put $H=\langle D,A,u_1,\ldots,u_{m+1}\rangle\le\mathcal S$, as an abstract
group. Use a separate formal generator for each entry, even if two entries coincide. Define
$P$ on these same symbols by exactly three lists of relations.
\begin{enumerate}
\item For each $d\in D$ impose relation~\eqref{eq:variation} using its chart.
\item For each member of $A$ impose its identity from Lemma~\ref{lem:comm}, replacing each
auxiliary $b$ by the factorization word in $D,A$. Keep $u_i$ as formal generators.
\item For each $u_i$ impose its factorization as a product of conjugates of members of $D$ by
words in $A$.
\end{enumerate}

Every relation holds for the actual sections, giving a surjection $P\to H$. With left sides
moved against inverse right sides, the exponent matrix in the displayed order has the form
\[
 \begin{pmatrix} I&0&0\\0&I&0\\ *&0&I\end{pmatrix}.
\]
In particular the presentation is balanced and both groups are perfect. In the quotient of
$P$ setting all $u_i=1$, list 2 kills $A$, then list 1 kills $D$. Thus the weight is at most
$m+1$.

Any $m$ elements of $H$ are killed by the same evaluation into $\SO$ by
Proposition~\ref{prop:family}, since $A$ gives density at every point by
Section~\ref{sec:local}. Precomposition with $P\to H$ gives a compact family with the same
property on $P$. Hence $w(P)=w(H)=m+1$. Finally any nontrivial section in $H$ is nonidentity
at some point. Evaluate into $\SU$ itself there. For completeness, reduce the ring generated
over $\Z$ by the finitely many matrix entries and inverse entries modulo a maximal ideal
after inverting a nonzero entry of the difference from identity. The residue field is finite
by the standard finite-type field lemma over $\Z$. The chosen entry survives, so the finite
matrix group separates the section from the identity.
\end{proof}

\begin{rem}
The partition of unity is finite. We first choose the identities for $A$ in terms of $u_i$
and arbitrary auxiliary sections. Only then do we factor those auxiliary sections. The
resulting $d_j(t)$ enter with their own single relators, without introducing generators for
the conjugating paths $\exp(tv)$. There is no iteration of a demand for further auxiliary
sections.
\end{rem}

\section{Realization by hyperbolic homology spheres}

\begin{lem}\label{lem:handles}
If $P$ has a finite balanced presentation with unimodular exponent matrix, there is a smooth
integral homology $4$-ball $W$ with $\pi_1(W)\cong P$ and a surjection $\pi_1(\partial W)\to
P$ induced by inclusion.
\end{lem}
\begin{proof}
Let $d$ be the number of generators of $P$. Attach $d$ one-handles to a smooth $4$-ball. The
boundary is a connected sum of $d$ copies of $S^1\times S^2$, and its inclusion induces an
isomorphism of fundamental groups onto the free group on the handles. Represent the $d$
relators by disjoint embedded circles in that boundary. Free homotopy suffices, and general
position in dimension three makes the finite family embedded and disjoint. Attach a
two-handle along each circle with any framing, giving a smooth oriented $W$.

Van Kampen gives $\pi_1W=P$. In the handle chain complex
\[
 0\longrightarrow\Z^d\xrightarrow{\ \partial_2\ }\Z^d
 \xrightarrow{\ 0\ }\Z\longrightarrow 0
\]
the columns of $\partial_2$ are the relator exponent vectors. Thus $W$ is an integral
homology ball. Poincar\'e--Lefschetz duality and the long exact sequence of the pair give
$H_*(\partial W;\Z)\cong H_*(S^3;\Z)$. Reading the handles in reverse from $\partial W$ uses
only indices $2,3,4$. Consequently the boundary inclusion is surjective on fundamental groups.
\end{proof}

\begin{lem}\label{lem:hyp}
Every closed connected oriented smooth $3$-manifold $M$ admits a smooth integral homology
cobordism to a closed hyperbolic $3$-manifold $Y$ admitting a map $Y\to M$ of absolute degree
one.
\end{lem}
\begin{proof}
By Auckly, Kim, Melvin and Ruberman \cite[Theorem~A]{AKMR}, applied to the trivial group
action, there is an invertible smooth $\Z[\pi_1(M)]$-homology cobordism from $M$ to a
hyperbolic $Y$. This gives an integral homology cobordism. Indeed, for either end the
corresponding relative complex over the group ring is a bounded acyclic complex of free
modules. It splits inductively from degree zero, so it remains acyclic after tensoring with
the trivial module.

Composing with an inverse places $Y$ as a separating hypersurface in $M\times[0,1]$.
Projection to $M$ on this hypersurface has degree one up to sign, since the first cobordism
identifies its fundamental class with that of the initial boundary in the product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $P\to H$ from Theorem~\ref{thm:algebra}, choose $W$ as in Lemma~\ref{lem:handles}, and
set $\Sigma=\partial W$.
Removing an open ball inside $W$ gives an integral homology cobordism between $S^3$ and
$\Sigma$, by excision. Hence $M=Y_0\mathbin{\#}\Sigma$ is in the same class as $Y_0$. The
free product map killing $\pi_1Y_0$ preserves our surjection to $P$.

Apply Lemma~\ref{lem:hyp} to $M$. The resulting map $Y\to M$ induces a surjection on
fundamental groups. Indeed, it lifts to the connected cover corresponding to its image
subgroup. An infinite-sheeted cover has zero ordinary top homology. For a finite-sheeted
cover the number of sheets divides the absolute degree, which is one.

The composite
\[
 \pi_1 Y\twoheadrightarrow \pi_1 M\twoheadrightarrow
 \pi_1\Sigma\twoheadrightarrow P\twoheadrightarrow H
\]
therefore transfers the simultaneous vanishing and density property.
Precomposition with this epimorphism pulls the compact family on $H$ back continuously. Finally, if $Y_0$
bounds a smooth integral homology ball, gluing the homology cobordism from $Y_0$ to $Y$ to
that ball gives such a filling of $Y$, by Mayer--Vietoris.
\end{proof}

\section{Finite quotients}

\begin{prop}
The profinite completions of $P$, $H$ and $\pi_1(Y)$ in the construction have topological
normal rank one.
\end{prop}
\begin{proof}
All three groups are perfect and have a nontrivial finite quotient, since each maps onto the
nontrivial residually finite group $H$.
In a nontrivial finite perfect quotient, the quotients by distinct maximal proper normal
subgroups are nonabelian simple. For each such kernel, the intersection of all the others
maps onto its simple quotient. Indeed each other kernel maps onto it and their iterated
commutator still maps onto it by perfection. For a single kernel the intersection over the
empty family is the whole group. Choose, for each kernel, an element in all the others that
is outside the chosen kernel. Their product avoids every maximal proper normal subgroup and
hence normally generates. In the profinite completion the closed conditions of normally
generating each finite quotient have the finite intersection property by passing to common
refinements. Compactness gives an element satisfying every condition. Its closed normal
closure must be the entire completion, since a nontrivial profinite quotient has a nontrivial
finite quotient.
\end{proof}

\end{document}